\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{24,65,103}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered,
  pdftitle={Almost all multiples of eight are Hadamard orders},
  pdfauthor={Caden Young},
  pdfkeywords={Hadamard matrices, weighing matrices, lower density, primes, sieve methods}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}

\newcommand{\T}{\mathsf T}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\enspace}
\allowdisplaybreaks[1]
\title[Hadamard orders divisible by eight]{Almost all multiples of eight\\ are Hadamard orders}
\author{Caden Young}
\date{}

\newcommand{\LL}{\mathcal L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\PP}{\mathcal P}
\newcommand{\A}{\mathcal A}

\begin{document}
\begin{abstract}
We prove that almost all multiples of eight are orders of real
Hadamard matrices. More precisely, all but
$O(X(\log\log X)^{-1+o(1)})$ integers $m\le X$ admit a Hadamard
matrix of order $8m$. Thus the lower density of Hadamard orders
is at least $1/8$. We label the columns of a weighing matrix so
that each row sees half the labels. We pair rows that see
complementary sets. To make each set occur as often as its
complement we add matrices in which the labels can be exchanged
independently in many groups of columns. We count the orders by
averaging a short interval prime sum over the prime divisors of $m$.
\end{abstract}
\maketitle

\section{Introduction}

Write $H(v)$ if some $A\in\{-1,1\}^{v\times v}$ satisfies
$AA^\T=vI_v$, and put
\[
                       D(x)=\#\{1\le v\le x:H(v)\}.
\]
Every Hadamard order greater than two is divisible by four.
How many of the multiples of four are Hadamard orders?

\begin{theorem}\label{thm:main}
As $X\to\infty$,
\begin{equation}\label{eq:main}
       \#\{1\le m\le X:H(8m)\ \text{fails}\}
                  \ll X(\log\log X)^{-1+o(1)} .
\end{equation}
In particular
\[
                      \liminf_{x\to\infty}\frac{D(x)}x\ge\frac18 .
\]
\end{theorem}

Thus three doublings suffice for almost every odd integer. To
obtain $D(x)\sim x/4$ it remains to show that two suffice for
almost every odd integer. Even this would allow infinitely many
exceptions to the Hadamard conjecture.

In~\cite{Y} we proved that $H(64m)$ holds for a positive lower
proportion of odd $m$. Farrell~\cite{F64} obtained $H(64m)$ for
almost all $m$ and subsequently~\cite{F16} obtained $H(16m)$
for almost all $m$. We use the addition of widths from~\cite{Y}
and a fourth moment argument following Farrell~\cite{F16}. The
prime estimates we use are unconditional.

\subsection{The last factor of two}
Suppose that in a weighing matrix of weight $n$ each row sees
$n$ distinct labels on its nonzero entries, drawn from a fixed set
of $2n$ labels. If two rows see complementary sets, their sum and
difference each see all $2n$ labels, once apiece. If we can pair
all the rows in this way we have doubled the weight without
changing the order.

We want the order to be $8nd$ with $d$ odd, so we cannot
afford to double it. We start with two matrices of different
orders. In the first, a row omits a small set of labels on
its own side and
sees just one label on the other side. For a row of the second
matrix to complete the pair, it must supply exactly the omitted
set and miss exactly that one label. The numbers of rows of the
two kinds agree in each of many groups, but the sets need not match.

We count the excess of each set over its complement. The
incidences of one and two labels in these counts allow us to
write the excesses as sums of simple differences. Each difference
can be canceled by adding a bounded number of direct sums,
each of order divisible by $16n$. We can correct all but one
group at once, using the maximum of their separate requirements.
In the remaining group the rows have so many labels in common
that we need only work with the few that vary.

\subsection{Counting the orders}
Write the prescribed odd integer as $m=rn$, where $r$ is prime.
After pairing we have a matrix of weight $2n$ in which each label
occurs on $4d'$ columns for some odd $d'$. We can increase this
number to $4r$ when $r$ is sufficiently large compared with $d'$.
A Hadamard matrix of order $4r$ then gives order $8m$.

How often can we do this for at least one prime divisor $r$ of
$m$? The construction asks for a prime a little below $m/r$.
For larger $r$ we may look for this prime in a longer interval. Consider two prime divisors $r,s$ and write
$m=rsk$. As $r$ varies in a fixed dyadic interval with $s,k$
fixed, the prime interval at $m/r=sk$ stays the same.
If $s$ is sufficiently large compared with $r$, the interval at
$m/s=rk$ is long enough to average the second prime count over
$r$. The pairs too close for this argument have small total
weight in the second moment.

All logarithms are natural except that $\log^*$ counts binary
logarithms down to a value at most two. A dyadic integer is a
power of two, including one.

\section{Adding widths}\label{sec:widths}

A \emph{weighing matrix} of weight $t$ is a square matrix $W$
over $\{0,1,-1\}$ with $WW^\T=tI$. Write $R(t,b)$ if there is such a matrix
of order $tb$ whose columns carry $t$ labels, with one sign
of each label in each row. Since $W^\T W=tI$, counting signs of any
one label gives $b$ columns of that label. We call $b$ the
\emph{width}. A \emph{conference matrix} of order $a$ is a
weighing matrix of weight $a-1$ with zero diagonal.

At fixed weight we can add widths by taking direct sums with
the same labels. Also $R(t,b)$ and $H(b)$ give $H(tb)$.
Indeed, right multiply each class of columns by a Hadamard
matrix of order $b$. Just one sign contributes to each entry
and the row Gram matrix is multiplied by $b$.

For a matrix of weight $n$ with $2n$ labels, all distinct in
each row support, call the set seen by a row its \emph{pattern}.
The counts are \emph{balanced} if complementary patterns occur
equally often. At order $2nb$ this gives $R(2n,b)$ by the row
pairing above. The supports of paired rows are disjoint, and
applying $\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
to every pair multiplies the Gram matrix by two.

\subsection{A common packet order}
We recall Kolpakov's packets~\cite{K}. Put $P^*(z)=P(z^{-1})^\T$.
A packet of length $l$ and order $b$ is a polynomial matrix
\[
              P(z)=\sum_{i=0}^{l-1}P_i z^i,\qquad
                     PP^*=P^*P=2lI_b .
\]
Give the indices two colors in equal numbers. In each $P_i$,
each row has one sign in each column color and each column has
one sign in each row color, with zeros elsewhere.

Fix a sufficiently large real $X$. By~\cite[Lemma~A.1]{Y}
we may use the same dyadic order $B\ge8$ for all positive
lengths through $4X$, with
\[
                         \log B=O(11^{\log^* X}).
\]
Indeed the smaller dyadic orders can be increased by direct sums.
Substitution of a cyclic shift of order $n$ in a packet of length
$n$ gives
\begin{equation}\label{eq:dyadic}
                          R(2n,B/2)\qquad(n\le4X).
\end{equation}
Label each column by its position in the cycle and its color.
Every block row sees every coefficient once, and the transpose
of the shift is its inverse.

Put
\begin{equation}\label{eq:powers}
       g=16^{6B},\qquad G=64g,\qquad D=2gG,\qquad M=Dg .
\end{equation}
Here $D$ without an argument is a parameter. We have
$M=(\log\log X)^{o(1)}$. Indeed $11^{\log^* y}=o(y)$, as
one sees by iterating $11\log_2 y\le y/2$ down to a fixed
threshold. Applying this after four logarithms gives
$\log B=o(\log\log\log\log X)$, so $B=o(\log\log\log X)$.

\subsection{The other width}
The following is the matrix result we need.

\begin{theorem}\label{thm:width}
Let $L=De$ for an odd positive integer $e$, and let $w=QL\le4X$
with $g\mid Q$ and $Q>0$. For an odd positive integer $u$ put
\[
             n=w-u,\qquad v=L-u,\qquad p=w-2u-1.
\]
Suppose $p$ is prime,
\[
       \min(u,v)\ge8gG^2,\qquad L\ge100(u+1),\qquad
                         L\ge u\log^3 u .
\]
For all sufficiently large $u$ we have
\[
                 R(2n,4d'),\qquad d'\ \text{odd},\qquad
                           d'\ll B^2 L^{14}.
\]
\end{theorem}

We prove Theorem~\ref{thm:width} in
Sections~\ref{sec:skew}--\ref{sec:last}. To see how the
widths will be used, let $r\le X$ be a prime congruent to
$1\bmod M$. A skew conference matrix of order $r-1$ exists by
Lemma~\ref{lem:skew} below. Adding the identity gives $H(r-1)$,
so $H(4r)$ follows by~\cite[Lemma~3.3]{Y}.

Write $b_0=B/2$. If $d'b_0\le r$, choose
$0\le i<b_0/4$ with $d'i\equiv r\pmod{b_0/4}$, possible
since $d'$ is odd. Then
\[
                       4d'i+b_0j=4r
\]
for some integer $j\ge0$. By \eqref{eq:dyadic} and
Theorem~\ref{thm:width} we have $R(2n,4r)$. Filling the
classes gives $H(8rn)$.

\section{Two skew matrices}\label{sec:skew}

We need a skew conference matrix at one order and a skew weighing
matrix of a prescribed weight at another. The same construction
gives both. Write $W_h$ for the Sylvester matrix of order $h$
with $W_2=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
and put $J_2=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.

\begin{lemma}\label{lem:skew}
\begin{enumerate}
\item[(i)] If $g\mid a$ and $1\le a\le4X$, there is a skew
conference matrix of order $a$.
\item[(ii)] Let $L=De\le4X$ with $e$ odd, $u$ a positive odd
integer and $v=L-u$. If $\min(u,v)\ge8gG^2$, there are a skew
weighing matrix $T$ of weight $(v-1)/2$ and a symmetric Hadamard
matrix $H_\ell$, both of order $\ell=L/2$, with
$TH_\ell=-H_\ell T$.
\end{enumerate}
\end{lemma}

\begin{proof}
\step{The matrices of order $g$.}
We use the construction of Verma~\cite[Lemmas~3.1 and~3.2]{V}.
At order $s=16^b$ it gives a skew conference matrix $N$, a
symmetric Hadamard matrix $E$ and $b$ sign matrices $L_i$ with
\[
                L_i^2=0,\qquad
                L_iL_i^\T+L_i^\T L_i=2sI.
\]
Distinct members of the list $N,E,L_1,\ldots,L_b$ anticommute
even if either or both are transposed.

For completeness we give the finite data. Each word below is one
row in hexadecimal, with the high bit first and a one denoting
$+1$. A zero denotes $-1$ except on the diagonal of $U$, which we
set to zero.
\begin{center}
\small\ttfamily
\begin{tabular}{ll}
U & 7ffd 159b 46a8 23d0 70e3 1a85 4949 2cce\\
  & 027f 6415 5746 2f23 1c70 7a1a b649 312c\\
P & 3e3b 46f7 a78f 8ada 945d ec91 f216 20bc\\
  & 75da 588f c13b dfbc b9f7 6b5d f2e9 ec6e\\
C & 73d9 ea6d f4ea bff4 5e8c 38c7 d9bf 92a1\\
  & bf0b f415 7326 925e ea92 5e73 26bf c7c7\\
F & df5e a7ea 466d 948c 8af4 f2bf ecc7 c126\\
  & a1a2 1508 92bc 733b 0b70 4025 3891 d916
\end{tabular}
\end{center}
By direct multiplication $U$ is skew conference, $P,C$ are
commuting symmetric Hadamard matrices, $U$ anticommutes with
$P,C,F$, and
\[
       PF=FP,\quad CF=-FC,\quad F^2=0,\quad FF^\T+F^\T F=32I .
\]
Start with $N=[0]$, $E=[1]$. At each step use
\[
  U\otimes I_s+P\otimes N,\qquad C\otimes E,\qquad
  F\otimes E,\quad P\otimes L_i\quad(1\le i\le b)
\]
in that order. The first two summands have disjoint supports
since $N$ has zero diagonal. They anticommute and their weights
add to $15+16(s-1)$. Among the terms beginning with $P$, the
second factors give anticommutation, also against the terms
beginning with $C$ or $F$ since $P$ commutes with both. The two
terms ending in $E$ anticommute by $CF=-FC$. These checks still
hold on transposing factors, and the two identities for the sign
matrices follow by tensor multiplication. Take $b=6B$.

\step{Splitting the shifts.}
For odd $q\le4X$ divide $1,\ldots,(q-1)/2$ into at most three
consecutive intervals of lengths $m_j$. On each interval we can
put sign polynomials $f_i$ on disjoint consecutive pieces covering
it, with
\[
             \sum_{i\ \mathrm{in}\ j} f_i(z)f_i(z^{-1})=m_j .
\]
Indeed, write $m_j=Bd+r$, $0\le r<B$. If $d>0$, right multiply
a packet of length $d$ and order $B$ by two diagonal blocks
$W_{B/2}$ on its column colors. In any row all $B$ entries are
sign polynomials of length $d$, since at each degree one sign
occurs in each color before multiplication. For these entries the sum
of $f_i(z)f_i(z^{-1})$ is $(B/2)2d=Bd$.
Translate the polynomials to consecutive pieces, which leaves
each product unchanged, and use $r$ singletons for the rest.
Thus fewer than $6B$ polynomials suffice in total.

Evaluate $f_i$ at the cyclic shift of order $q$ to get $A_i$,
using a different $L_i$ for each polynomial. Put
\[
 \begin{aligned}
 B_i^\pm&=A_i\otimes L_i\ \pm A_i^\T\otimes L_i^\T,\\
 K_0&=I_q\otimes N,\qquad K_j=\sum_{i\ \mathrm{in}\ j} B_i^-,
       \qquad H_*=I_q\otimes E+\sum_i B_i^+ .
 \end{aligned}
\]
The positive and negative shifts are disjoint and exhaust the
nonzero shifts. The terms at different indices anticommute
because circulants commute, including their transposes. At one
index, $L_i^2=0$ gives $B_i^+B_i^-=-B_i^-B_i^+$ and
\[
              B_i^\pm(B_i^\pm)^\T=2g A_i A_i^\T\otimes I_g .
\]
Consequently $K_0$ and the $K_j$ are pairwise anticommuting skew
matrices with disjoint supports and weights $g-1$ and $2gm_j$.
They all anticommute with the symmetric Hadamard matrix $H_*$,
whose weight is $g+2g\sum_j m_j=qg$. Their sum is skew conference.
Taking $q$ to be the odd part of $a$ proves (i) by repeated
doubling, since $C'\otimes W_2+I\otimes J_2$ is skew conference
whenever $C'$ is, by $W_2J_2=-J_2W_2$.

\step{Choosing the weight.}
For (ii) write by division
\[
   (v-1)/2=c+4g m_1+2gGm_2,\qquad 0\le c<4g,\quad 0\le m_1<G/2 .
\]
Since $m_2\le e/2-(u+1)/(4gG)$, we have $m_1+m_2\le(e-1)/2$.
Use $q=e$ and take a third interval for the remaining shifts.

Put $h=G/4$. At order $h$ take the sum $R$ of the matrices
\[
      I_{h/2^{i+1}}\otimes J_2\otimes W_{2^i}
                  \qquad(0\le i<\log_2 h)
\]
for the set bits $2^i$ of $c<h$. These matrices have disjoint
supports, since the first binary coordinate at which the row and
column differ is the position of $J_2$. They are skew of weights
$2^i$, anticommute in pairs and anticommute with $W_h$. In each
comparison just one $J_2$ meets a $W_2$. Thus $R$ has weight $c$.
Set
\[
   Z=J_2\otimes J_2\otimes R,\qquad Y=W_2\otimes I_{2h}.
\]
Then $Z$ is skew and anticommutes with both $Y$ and $W_G$, which
commute with each other. Now take
\[
   T=I_{eg}\otimes Z+K_1\otimes Y+K_2\otimes W_G,\qquad
   H_\ell=H_*\otimes W_G .
\]
The three terms of $T$ use disjoint shifts, including zero for the
first. They are skew, anticommute in pairs and anticommute with
$H_\ell$. Their weights add to $c+4gm_1+2gGm_2$, as required.
\end{proof}
\section{The first two matrices}\label{sec:start}

Use the hypotheses of Theorem~\ref{thm:width}. Put
\[
      a=p+1=n-u,\quad k=u+1,\quad t=k/2,\quad
      \ell=L/2,\quad j=\ell-u .
\]
Thus $w=n+u$, $w+a=2n$ and $v-1=L-k$. We shall use
$2d$ copies of a matrix of order $2w$ and one of order $4ad$,
where $d$ is odd. Both matrices will have weight $n$.

\subsection{The labels}
Take disjoint sets $A,A',E$ of sizes $a,a,2u$. Put
$\A=A\cup E$, $\A'=A'\cup E$. Split $A$ into $Q-1$ groups
$A_i$ of size $L$ and one group $A_0$ of size $2j=L-2u$.
Do the same on the primed side. This partitions $\A,\A'$ into
$Q$ groups each of size $L$ on adjoining $E$ to both groups
numbered zero. The labels of $E$ have the same positions on
both sides. We call group zero exceptional.

In an ordinary group $i$ the two patterns we wish to pair are
\begin{equation}\label{eq:patterns}
             (\A\setminus S)\cup\{b\},\qquad
             (A'\setminus\{b\})\cup S,\qquad
             S\subset A_i,\quad |S|=k,\quad b\in A'_i .
\end{equation}
Call $b$ the marker. Write $f(S,b)$ for the number of rows of
the first type less the number of rows of the second. We have
a second array $f'$ on interchanging the two sides. The rows
in group zero will see all ordinary labels on one side and none
on the other.

\subsection{The first matrix}
Let $C$ be a skew conference matrix of order $Q$ and use
$T,H_\ell$ from Lemma~\ref{lem:skew}. Put
\[
   H_L=H_\ell\otimes W_2,\quad
   P=C\otimes H_L+I_Q\otimes T\otimes W_2,\qquad
   W^{(1)}=\begin{pmatrix}P&I_w\\I_w&-P^\T\end{pmatrix}.
\]
The summands of $P$ are disjoint, skew and anticommuting.
Their weights add to $(Q-1)L+v-1=n-1$, so $W^{(1)}$ has
weight $n$. Label its halves by $\A,\A'$, once each. Within a
group use $\ell$ pairs of positions, one pair per index of $T$.
Each row sees the other groups of its half in full and misses
$k$ labels in its own group. Both positions of its own pair are
missed since $T$ is skew. Thus the opposite label supplied by
the identity never occurs twice, even for a label in $E$.
This gives the first patterns in \eqref{eq:patterns} and their
primed versions in all ordinary groups.

\subsection{Four squares}
To supply the $k$ labels in the second pattern we use
Lagrange's four-square theorem to write
$k=r_1^2+\cdots+r_4^2$ with $r_i$ nonnegative integers. We
first record the small matrices needed for this purpose.

\begin{lemma}\label{lem:square}
For every integer $r\ge1$ there is a symmetric weighing matrix
of weight $r^2$ and odd order $b(r)\le4r^2(1+\log r)$.
\end{lemma}

\begin{proof}
For each exact odd prime power divisor $h$ of $r$, take one
nonzero representative of each one-dimensional subspace of
$\mathbb F_h^3$. Use the quadratic character of the dot product
as the entry, with character zero at zero. The order is
$h^2+h+1$ and each row vanishes on $h+1$ points. For two
different rows the two linear forms are independent, so the
product sum over all vectors is zero. The product is constant
on nonzero multiples of a vector, giving the same conclusion
on the representatives.

For $2^\nu\parallel r$, $\nu>0$, put $F=\mathbb F_{2^{2\nu+1}}$
and $\psi(x)=(-1)^{\operatorname{Tr}_{F/\mathbb F_2}(x)}$. Set
\[
        f_0(x)=2^{-\nu-1}\sum_{y\in F}\psi(y^3+xy),\qquad
        W_{ij}=f_0(ij)\quad(i,j\in F^\times).
\]
Cubing permutes $F$, so $f_0(0)=0$. In the square of the
sum use $y,y+h$ for the two variables. Under the trace the
terms $hy^2+h^2y$ have linear coefficient $h^{2^{2\nu}}+h^2$.
This vanishes just at $0,1$, as is seen by squaring. Hence
\[
            f_0(x)^2=\tfrac12(1+\psi(1+x)).
\]
Thus $W$ has entries $0,\pm1$ and row weight $4^\nu$.
For $c\in F^\times$, $c\ne1$, expanding
$\sum_x f_0(x)f_0(cx)$ gives a constant times
$\sum_y\psi((1+c^3)y^3)=0$. This proves orthogonality.

Tensor these matrices, taking $[1]$ for $r=1$. The ratio of
the order to $r^2$ is at most
\[
       2\prod_{p\mid r}(1-1/p)^{-1}
       \le 2\zeta(2)\sum_{m\mid r}1/m\le4(1+\log r).
\]
\end{proof}

For a zero summand use $[0]$ and $b(0)=1$. Put $b_i=b(r_i)$,
$b_*=\max_i b_i$ and $d=\prod_i b_i$. Thus $d$ is odd,
$b_*\ll u\log u$, $2b_*\le j$ and $d\ll L^4$ for large $u$,
by $L\ge u\log^3 u$. On the product of the four index sets
let $P_i$ act by the $i$th matrix on coordinate $i$ and by
identity on the others. The $P_i$ are symmetric and commute.
Define real matrices $D_0,D_1$ of order $2d$ by
\[
         D_0+\mathrm iD_1=
         \begin{pmatrix}
          P_1+\mathrm iP_2&P_3+\mathrm iP_4\\
          -P_3+\mathrm iP_4&P_1-\mathrm iP_2
         \end{pmatrix}.
\]
Both complex Gram matrices are $\sum P_i^2=kI$ on each
diagonal block and zero off the diagonal. In particular
\begin{equation}\label{eq:four}
\begin{gathered}
 D_0D_0^\T+D_1D_1^\T=D_0^\T D_0+D_1^\T D_1=kI,\\
 D_0D_1^\T=D_1D_0^\T,\qquad D_0^\T D_1=D_1^\T D_0 .
\end{gathered}
\end{equation}

\subsection{The second matrix}
Since $p=w-2u-1\equiv1\bmod4$, there is a symmetric
Paley conference matrix $C_p$ of order $a$~\cite{Paley} and a skew signed
permutation $J$ anticommuting with it. To see both assertions
in the same construction,
choose representatives $v_x$ of the projective line over
$\mathbb F_p$. With $\chi$ the quadratic character put
$(C_p)_{xy}=\chi(\det(v_x,v_y))$. The same argument with two
linear forms as in Lemma~\ref{lem:square} proves orthogonality.
For a nonsquare $c$ use $P_c=\left(\begin{smallmatrix}0&c\\1&0
\end{smallmatrix}\right)$. When $P_cv_x=\lambda v_y$ put
$Je_x=\chi(\lambda)e_y$. Then $J^2=\chi(c)I=-I$ and
$J^\T C_pJ=\chi(-c)C_p=-C_p$.

Set
\[
\begin{aligned}
 U&=C_p\otimes I_{2d},&
 V&=I_a\otimes D_0+J\otimes D_1,\\
 W^{(2)}&=\begin{pmatrix}U&V\\V'&-U\end{pmatrix},&
 V'&=I_a\otimes D_0^\T+J\otimes D_1^\T .
\end{aligned}
\]
In $V$ the two terms are disjoint because $J$ has zero
diagonal. The same holds in $V'$, and $|V'|=|V|^\T$ entrywise.
By \eqref{eq:four} both have weight $k$. Also
$U(V')^\T=U(I_a\otimes D_0-J\otimes D_1)=VU$.
Thus $W^{(2)}$ has weight $p+k=n$.

Use the pairs of $J$ as pairs of positions in $A$ and in $A'$.
In a group of size $2m$, $m=\ell$ or $j$, write a position as
$(x,\delta)$ with $x$ modulo $m$ and a tag $\delta=0,1$. Call an
index of the inner factor of order $2d$ a channel. It has
coordinates $(c,z_1,\ldots,z_4)$, where $c=0,1$ is the block
index and $0\le z_i<b_i$. In this channel give the column at
$(x,\delta)$ the label
\[
      \left(x+cb_*+\left(\sum_i z_i\bmod b_*\right),\delta\right),
\]
reducing the first coordinate modulo $m$. Label the two halves
by $A,A'$ respectively. At fixed channel these are bijections
in each group, so a row of $U$ misses exactly the label of the
column at its own index.

In a row of $V$ the two terms use different tags $\delta$.
For a given tag and column bit $c$, just one of the four
coordinates $z_i$ can vary, and its values are distinguished
by the sum modulo $b_*$. The two bits use disjoint intervals
before translation since $2b_*\le m$. The same holds in $V'$.
This proves that the $k$ labels are distinct and gives the
second patterns in \eqref{eq:patterns} and their primed versions.

\subsection{The differences in one group}
In the direct sum of $2d$ copies of $W^{(1)}$ and one of
$W^{(2)}$ the order is $4d(w+a)=8nd$. Each label occurs on
$4d$ columns, including the labels of $E$ which occur in both
halves of $W^{(1)}$. There are $O(dL)$ rows in each group,
including group zero.

Fix $i>0$. We have $\|f\|_1+\|f'\|_1\le8dL$. For $f$ the
following hold, and likewise for $f'$.
\begin{enumerate}
\item The total at each marker is zero. Each marker is supplied
by the identity $2d$ times and missed by the dense block $-U$
once per channel.
\item Each point $x\in A_i$ has degree zero, summing $f(S,b)$
over $S\ni x$ and all $b$. It is omitted $k$ times per copy
in the first matrix, and supplied by $2d$ columns of weight
$k$ in $V'$.
\item Each pair of distinct points in $A_i$ has even degree.
The first contribution has the factor $2d$. Any two columns of
$V'$ meet in an even number of rows by orthogonality. Sum over
the columns of the two labels, using distinctness in each row.
\end{enumerate}
Finally the two arrays have the same mixed counts over the integers,
\begin{equation}\label{eq:mixed}
       C_{xb}=\sum_{S\ni x} f(S,b)=\sum_{S'\ni b} f'(S',x)
                       \quad(x\in A_i,\ b\in A'_i).
\end{equation}
Indeed the first counts use the zeros of the same diagonal
group of $P$ and $P^\T$. The second use opposite ends of the
same entries of $|V|$ and $|V'|=|V|^\T$, since the label
missed by $U$ is the label at the row index.

\section{Differences of sets}\label{sec:diff}

We first work with counts alone. For each marker in an ordinary
group we shall apply the first part of the next lemma. We need
the second part only after summing over markers, since this is
where we have the parity of the pair degrees.

For a $k$-subset $S$ of a finite set $\Omega$ let $e_S$ denote
its basis vector. Write $U+x$ for $U\cup\{x\}$. Put
\[
\begin{aligned}
 \Delta_U(a,x;b,y)&=e_{U+a+b}-e_{U+x+b}-e_{U+a+y}+e_{U+x+y},\\
 \Gamma_V(a,x;b,y;c,z)&=\Delta_{V+c}(a,x;b,y)-\Delta_{V+z}(a,x;b,y).
\end{aligned}
\]
The displayed points are distinct and outside the indicated
sets $U,V$ of sizes $k-2,k-3$ respectively. Call $\Delta$ a
rectangle. The degree of a point or pair in $\sum h_S e_S$
is the sum of $h_S$ over sets containing it.

\begin{lemma}\label{lem:sets}
Let $k\ge3$, $|\Omega|\ge k+3$ and let $h$ be an integral vector
on the $k$-subsets with all point degrees zero.
\begin{enumerate}
\item It is a sum of $O(k^2\|h\|_1)$ signed rectangles.
\item If all pair degrees are even, it is a sum of
$O(k^3\|h\|_1)$ signed copies of $2\Delta$ and $\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a $k$-set $S_0$. The total coefficient is zero by summing
the degrees. Expand each $e_S-e_{S_0}$ along a path of at most
$k$ single exchanges. Each step has the form
$e_{U+a}-e_{U+x}$ with $|U|=k-1$. Changing $U$ by one exchange
changes this step by a rectangle.

Fix a point $o$. When neither endpoint is $o$, first remove $o$
from $U$ if necessary by one exchange, then split the step at
$e_{U+o}$. For each endpoint $a\ne o$ choose one fixed set of
$k-1$ points avoiding $a,o$. Move every step between $a$ and
$o$ to this set by at most $k-1$ exchanges. Its net coefficient
is now zero by the degree of $a$, since the rectangles put
aside have zero point degrees. This proves the first assertion.

Work modulo $2\Delta$ and $\Gamma$. A rectangle can be put on
any other allowed set $U$ by at most $k-2$ third differences,
and its sign can be changed using one doubled rectangle.
We may therefore write $[a,x;b,y]$ for its class, ignoring
order within and between the pairs and counting modulo two.
We use
\[
\begin{aligned}
 \relax[a,x;b,y]&=[a,x;b,z]+[a,x;z,y],\\
 [o,a;b,c]+[o,b;a,c]+[o,c;a,b]&=0 .
\end{aligned}
\]
Take a common $U$ avoiding the four or five displayed points.
The first identity telescopes, and the second holds over the
integers with signs $+,-,+$. Thus either identity costs $O(k)$
generators, including the changes of $U$ and sign.

Split through $o$ to reduce every rectangle to at most two terms
$W(a;b,c)=[o,a;b,c]$. Fix distinct points $j,l$ other than $o$.
For $a\notin\{o,j,l\}$ put
\[
           T_{ja}=T_{aj}=W(j;a,l),\qquad T_{jl}=T_{lj}=0 ,
\]
where the last definition covers the pair $j,l$.
For distinct $a,b$ outside $\{o,j\}$ put
\[
                       T_{ab}=W(a;b,j)+T_{ja}.
\]
Then $T_{ab}=T_{ba}$, since
\[
       W(a;b,j)+W(b;a,j)=W(j;a,b)=T_{ja}+T_{jb}.
\]
Splitting through $j$ now gives
\[
                       W(a;b,c)=T_{ab}+T_{ac}
\]
for all triples. When $a=j$ split through $l$ instead, and
when $b$ or $c$ equals $j$ use the definition directly.

The rectangle $W(a;b,c)$ has odd degree at precisely
$ob,oc,ab,ac$, of which only $ab,ac$ avoid $o$. Passing to the
quotient preserves pair degrees modulo two, since the pair
degrees of $\Delta_U$ are independent of $U$. Thus every
unordered $T_{ab}$ occurs an even number of times in the
resulting expression. Each abbreviates at most two rectangles.
Order the subscripts and cancel the copies in pairs. This
uses a bounded number of identities per original rectangle,
each costing $O(k)$ generators, as asserted.
\end{proof}

\subsection{Using only positive numbers of copies}\label{sec:positive}
To realize a difference by matrices, we must be able to obtain
both signs by adding copies. We give the argument once for the
two applications below.

Start with a labeling giving zero in the counts under
consideration. Choose at most three disjoint pairs of columns
and exchange labels within any subset of the pairs. Write $D_J$
for the counts after the exchanges in $J$, so $D_\varnothing=0$.
For nonempty $I$ put
\begin{equation}\label{eq:inclusion}
       F_I=\sum_{J\subseteq I}(-1)^{|I|-|J|}D_J,\qquad
       D_I=\sum_{\varnothing\ne J\subseteq I}F_J .
\end{equation}
Only terms involving a column of every pair in $I$ survive in
$F_I$, by cancellation in any unused exchange.

In each application we check that on these terms a common
transposition of the two labels of a pair in $I$ acts just as
toggling that exchange. Thus it negates $F_I$. We may realize
$F_I$ by taking one copy for $D_I$ and adding realizations of
$-F_J$ for all nonempty proper subsets $J$ of $I$. Transposing
the two labels throughout this sum gives $-F_I$. Starting at
$|I|=1$ gives costs of at most $1,3,13$ copies for the three
sizes. In particular no subtraction of a matrix is needed.

\section{Correcting the ordinary groups}\label{sec:ordinary}

We next construct two more matrices. Initially the counts
$f,f'$ of Section~\ref{sec:start} for these matrices vanish
in every ordinary group. We will exchange labels on a few
columns to obtain the differences we want.

\subsection{Two intervals of shifts}
Write $Z_m$ for the cyclic shift with row $x$ meeting column
$x+1$ modulo $m$. For a packet of length $l\le m$ and order
$c$ put
\begin{equation}\label{eq:interval}
    Q(r)=\sum_{h=0}^{l-1}Z_m^{r+h}\otimes P_h,\qquad
    K(r)=\begin{pmatrix}0&Q(r)\\Q(r)^\T&0\end{pmatrix}.
\end{equation}
Then $K(r)$ is symmetric of weight $2l$ and order $2mc$.
A row in half $\sigma=\pm1$ at position $x$ sees both colors
once at each position $x+\sigma(r+h)$ in the opposite half.
Here we use the column condition on the packet as well as the
row condition.

For length $t=k/2$ we need to distinguish two rows meeting
the same column. We describe a special packet of order $4B$
using the insertion in~\cite[Lemma~4]{K}. Write $t=2a_1+a_2$
with $a_2=1$ or $2$ and $a_1\ge1$. Take a packet $P$ of length
$a_1$ and order $B$. For length $a_2$ take $P'=W_2$ or
$W_2\operatorname{diag}(1,z)W_2$, respectively. With $D_0,D_1$
the projections on the two colors of $P$ in color order, put
\[
\begin{aligned}
 C_0&=W_2\otimes I_{B/2},&
 U_0&=\big(C_0(D_0+z^{a_1+a_2}D_1)P\big)\otimes I_2,\\
 V_0&=I_B\otimes z^{a_1}P',&
 F^\#&=z^{t-1}F^* .
\end{aligned}
\]
Use
\begin{equation}\label{eq:special}
                   \begin{pmatrix}U_0&V_0\\-V_0^\#&U_0^\#\end{pmatrix}.
\end{equation}
The two factors $U_0,V_0$ commute, giving zero mixed Gram
block. Their Gram scalars $4a_1,2a_2$ add to $2t$.
Color by the sum modulo two of the two tensor colors, ignoring
the outer block. At each exterior degree only the diagonal
blocks occur. In $C_0D_iP_h$ each row uses one row of $P_h$
of color $i$. Each column is met by a unique row of that color
before applying $C_0$, which copies it once into each color.
The second coordinate stays fixed. In the middle interval only
the off-diagonal blocks occur and $P'$ supplies both colors.
This checks the two color conditions, also after reversal and
transposition.

Use \eqref{eq:interval} twice, with the following choices.
\[
\begin{array}{c|c|c|c|c}
       &l&r&m&c\\ \hline
 K_s &t&0&\operatorname{lcm}(\ell,j)&4B\\
 K_l &\ell-t&t&\ell&B
\end{array}
\]
Use \eqref{eq:special} in $K_s$. Increase the order of $K_l$
by direct sums to the order
\[
                   b=8B\operatorname{lcm}(\ell,j)\ll BL^2
\]
of $K_s$. Both orders before equalization are divisible by four.

\subsection{The two matrices}
Use the same $C,C_p,H_L$ as in Section~\ref{sec:start}. Put
\[
     P=C\otimes H_L\otimes I_b+I_w\otimes K_l,\qquad
     U=C_p\otimes I_b,\qquad V=I_a\otimes K_s .
\]
Take the direct sum of
\begin{equation}\label{eq:unit}
          \begin{pmatrix}P&I\\I&-P^\T\end{pmatrix},\qquad
          \begin{pmatrix}U&V\\V&-U\end{pmatrix}.
\end{equation}
Call this one copy. In $P$ the two terms are disjoint and
commute, one skew and the other symmetric. Their weights add
to $(Q-1)L+v-1=n-1$. The matrices $U,V$ are symmetric and
commute, with weights $p,k$. Thus both matrices in
\eqref{eq:unit} have weight $n$. Their total order is $4nb$.

Use $\A,\A'$ on the first matrix and $A,A'$ on the second.
Within a group of size $2m_0$ use positions $z$ modulo $2m_0$.
In the respective inner matrices $K_l,K_s$ a channel now has
a half $\sigma$, a cyclic index $x$, a color $\delta=0,1$ and
a remaining index including any copy number. At a fixed channel
give the column at $z$ the label
\[
                         z+2x+\delta\pmod{2m_0}.
\]
The periods are multiples of $m_0$ in each case. Align the
shared positions of $E$ in the two halves of the first matrix.
Every label occurs on $2b$ columns.

A row of the first matrix sees the other groups in its half in
full. In its own group the labels it misses are precisely
\begin{equation}\label{eq:omitted}
                z+2(x+\sigma h)+\epsilon
                 \quad(0\le h<t,\ \epsilon=0,1)
\end{equation}
modulo $L$, since $K_l$ uses the complementary shifts modulo
$\ell$. The marker on the other side is $z+2x+\delta$, among
these omissions, so a shared label cannot be repeated.
In the second matrix a row misses $z+2x+\delta$ on its own
side and sees \eqref{eq:omitted} on the other side. These
labels are distinct even modulo $2j$, since $j>t$.

In every ordinary group the counts agree exactly. For each
$\sigma,\delta$ there are $b/4$ channels in either matrix.
As $z$ varies, the marker runs through the group and the
set relative to it is always
$\{2\sigma h+\epsilon-\delta:0\le h<t,\ \epsilon=0,1\}$.
This proves $f=f'=0$ for the new copy.

\subsection{Exchanges in one group}
Fix $i>0$. We can permute $A_i,A'_i$ separately throughout
\eqref{eq:unit}. We can also exchange the labels of two
columns in just one channel of one half of the second matrix,
provided the $k$ labels seen in the sparse part remain distinct.
The dense part still sees its whole side except for the label
at the row index. In other groups the permuted group is seen
in full or missed in full. Thus the choices are independent
between groups.

View the support of $V$ as a bipartite graph on the column
indices of the two halves. A vertex on the primed side is the
center of a star with $k$ leaves on the unprimed side. The
column at the row index is absent from the dense support.
Its label, the label of the center, is the missing marker.
The leaf labels form the set $S$ in the second pattern
of \eqref{eq:patterns}. Such a star contributes $-e_{S,b_1}$
to $f$ if the marker is $b_1$, where $e_{S,b_1}$ denotes
the basis vector at $(S,b_1)$. Reading the same edges in
reverse gives the contributions to $f'$. Every vertex of a
star has the same physical position $z$, since $V=I_a\otimes K_s$.

Choose a primed center at $z=x=0$, with $\sigma=+1$ and
packet index in the upper block of \eqref{eq:special}. Take
one leaf at shift $0$, one at $t-1$ and one in the middle
interval of the packet. The first two leaves have exactly two
common centers. Indeed a cyclic interval of $t$ positions
containing $0,t-1$ has unique start $0$ since the period is
greater than $2t$. Any common center must therefore have $x=0$,
$\sigma=+1$. There are at most two choices by the column
condition at shift zero, and an even number by orthogonality
of the two columns. One is the chosen center.

These two indices are the two copies made by $C_0$ in the
first coefficient of $U_0$. They differ in the first tensor
color and have the same second coordinate. Thus their marker
labels differ. The middle leaf meets just the chosen center
of the two, since $V_0$ fixes the first tensor index. Notice
also that the two centers have \emph{the same set of leaf
labels}, namely $\{0,\ldots,k-1\}$ by \eqref{eq:omitted}.

Use up to three of the chosen vertices in a calculation.
Exchange each with a column in its own half and channel at
a different one of $z=4k,8k,12k$. The initial labels at
$z=0$ lie in $[0,k-1]$. The new labels are farther than $k$
from this interval and from one another cyclically, since
$L\ge100k$. The leaf labels of every star initially lie in a
cyclic interval of length $k$, also for $\sigma=-1$. Hence a
star containing a physical endpoint as a leaf never contains
the other label of the exchange on that side. The same is
automatic at a center. Every subset of the exchanges is valid.

Apply \eqref{eq:inclusion} to the two arrays of counts. In a
surviving star every indicated exchange acts as the corresponding
transposition of labels on its side. A common transposition
throughout both matrices therefore negates the difference.
For two or more exchanges a surviving star can involve only
the chosen vertices at zero, since the other positions are
distinct and nonzero.

\subsection{The available differences}
For distinct $a_1,x\in A_i$ and $b_1,y\in A'_i$ put
\[
 J_U(a_1,x;b_1,y)=e_{U+a_1,b_1}-e_{U+x,b_1}
                       -e_{U+a_1,y}+e_{U+x,y},
\]
where $|U|=k-1$ and $U\subset A_i$ avoids $a_1,x$.
Write $J'$ for the primed version, and use a subscript
on parentheses to place a rectangle or third difference at
one marker. We obtain either sign of each of the following
with a bounded number of copies of \eqref{eq:unit}.
\begin{enumerate}
\item One leaf and the center give
$J_U(a_1,x;b_1,y)+J'_{U'}(b_1,y;a_1,x)$.
There is one star in each direction on this edge, and they
enter the counts with the same sign. The other leaves on
the two sides can be prescribed independently by permuting
$A_i,A'_i$.
\item The first and last leaves and the center give
$(\Delta_U)_{b_1}-(\Delta_U)_y$. There is only the chosen
star, since in the reverse direction two centers would be
needed.
\item The three leaves give $(\Gamma_V)_{b_1}$ by the middle
leaf property. The first and last leaves alone give
$(\Delta_U)_{b_1}+(\Delta_U)_{b_2}$ at the two common centers.
The sets $U$ agree by \eqref{eq:omitted}. Adding a difference
from part 2 gives $(2\Delta_U)_{b_1}$.
\end{enumerate}
Permuting the labels gives any allowed choices of points and
sets in parts 2 and 3. By symmetry we have the primed versions
as well.

\subsection{How many copies are needed?}
Put $N=\|f\|_1+\|f'\|_1$ for the original counts in one group.
The mixed matrix \eqref{eq:mixed} has all row and column sums
zero. Fix a root on each side. For each entry off the root row
and column use the rectangle with that entry and the two roots,
with coefficient the entry itself. The zero sums determine
the entries on the root row and column, so these rectangles give
the whole matrix. There are at most $kN$ signed terms, since
each $(S,b_1)$ contributes to $k$ mixed counts. Indeed the change
$J_U(a_1,x;b_1,y)$ adds
\[
             (e_{a_1}-e_x)(e_{b_1}-e_y)^\T
\]
to the mixed matrix, independently of $U$, and the primed
change adds the same matrix when read in the order of
\eqref{eq:mixed}. Thus part 1 cancels the mixed counts on
both sides at once. Each change has zero marker and point
degrees and sums to zero over markers as a vector on sets.

The remaining norm is $O(kN)$. At each marker separately the
point degrees are now zero by \eqref{eq:mixed}. Decompose
into $O(k^3N)$ rectangles in total by Lemma~\ref{lem:sets}(1).
Use part 2 above to move all rectangles on each side to one
marker there. The vector at this marker is exactly the original
sum over markers, of norm at most $N$. It has zero point
degrees and even pair degrees. By Lemma~\ref{lem:sets}(2) and
part 3 above, $O(k^3N)$ copies suffice to cancel it.

Take the maximum of the required numbers of copies over the
ordinary groups, leaving a group unchanged in any extra copy.
Since $N\le8dL$, we have used $O(dL^4)$ copies in all.
Every ordinary row now has a complementary partner. Set these
pairs aside.

\section{The exceptional group}\label{sec:last}

The remaining rows see one side of the ordinary groups in full.
This allows us to apply Lemma~\ref{lem:sets} with $v$ in place
of $n$. A factor of $n$ in the number of copies here would
already make the resulting width too large.

\subsection{Orienting the patterns}
Consider all rows before setting the pairs aside. Each label
occurs on the same number of columns, hence in half the rows
by the column weights and distinctness on every row. Each pair
of labels occurs in an even number of rows, by summing the
even intersection sizes over the corresponding pairs of
columns. The total order is divisible by four.

Fix a label $z\in A\setminus A_0$. Keep each pattern containing
$z$ with coefficient $+1$. Replace each other pattern by its
complement with coefficient $-1$. This cancels the ordinary
pairs. The signed vector has total zero and all point degrees
zero, since the number seeing both $x,z$ equals the number
seeing neither. Its pair degrees are even. Indeed, writing
$I_x$ for presence of $x$ in the original row, the degree at
distinct $x,y$ modulo two is
\[
        \sum_{\rm rows} I_xI_y+
        \sum_{\rm rows}(1-I_z)(1+I_x+I_y)=0\pmod2
\]
by the half counts and even pair counts.

Every remaining oriented pattern consists of $A\setminus A_0$
and a $v$-subset of $\Omega=A_0\cup A'_0\cup E$, where
$|\Omega|=2v$. The signed vector on these subsets retains
zero point degrees and even pair degrees. Its norm is at most
the number of exceptional rows. There are $O(dL)$ to start
with and $O(bL)$ in each copy of \eqref{eq:unit}, giving
\begin{equation}\label{eq:residual}
               O\big(L(d+dL^4b)\big)=O(dBL^7).
\end{equation}
Apply Lemma~\ref{lem:sets}(2) on $\Omega$ and adjoin the
fixed set $A\setminus A_0$ to the common set of each
difference. It remains to realize signed copies of $2\Delta$
and $\Gamma$ on $n$-sets at bounded cost in copies,
independently of $n$.

\subsection{Isolating one row}
Work with pattern counts modulo balanced vectors, that is,
with $e_S+e_{S^c}=0$. A vector is zero in this quotient
exactly when its coefficients agree on complementary pairs.
In particular the orientation just used preserves its class.

Write $n=2h+1$. In \eqref{eq:interval} use a packet of length
$h$ and order $B$ with $m=n$, $r=1$. Put
\[
            W=\begin{pmatrix} I&Q(1)\\Q(1)^\T&-I\end{pmatrix}.
\]
Then $W^2=nI$ and the order is $2nB$. Index the $2n$ labels
by a position modulo $n$ and a color. At an index with half
$\sigma$, position $x$ and color $\delta$, put label
$(x,\delta)$ on the column. The pattern of the row is
\begin{equation}\label{eq:cycle}
         (x,\delta),\qquad (x+\sigma i,0),(x+\sigma i,1)
                                  \quad(1\le i\le h).
\end{equation}
These patterns are balanced by changing the half and color
at fixed position and remaining index.

No row meeting this particular column sees either label
at position $x-\sigma h$. For a positive column the possible
rows are its own and negative rows at $x+1,\ldots,x+h$.
Their positions in \eqref{eq:cycle} all lie between $x+1-h$
and $x+h$. Negating the positions proves the other case.

Take four copies of $W$ as one unit. In the first copy
choose a positive row at position zero with color zero.
Choose its own column and the two negative columns of color
zero that it meets at $h$ and $h-1$. Pair each of these with a
column of color zero in a different one of the other copies,
as follows. The letters also denote the initial labels.
\[
 \begin{array}{c|cc|c|cc}
      &\text{half}&\text{position}&&\text{half}&\text{position}\\ \hline
    a&+&0&x&-&h+1\\
    b&-&h&y&+&2h\\
    c&-&h-1&z&+&2h-1
 \end{array}
\]
All six labels are distinct. By the exclusion just proved at
both endpoints, every subset of the exchanges preserves
distinctness, and a transposition of the two labels acts on
surviving rows as the exchange. Thus \eqref{eq:inclusion}
applies in the quotient.

Only the first copy contributes to $F_{12}$ and $F_{123}$.
Columns $a,b$ occur together in exactly rows $a,b$ by the
identity blocks and symmetry. Of these only row $a$ meets
column $c$. Hence $F_{123}$ is a signed third difference, and
\[
             F_{12}=\Delta_{U_1}(a,x;b,y)+\Delta_{U_2}(a,x;b,y)
\]
where $U_1,U_2$ are the other labels of the two rows.
They agree on both colors at positions $1,\ldots,h-1$.
Their one further label has color one at $h$ and at zero,
respectively. For instance, at $n=7$ the two rows have patterns
\[
  \{0_0,1_0,1_1,2_0,2_1,3_0,3_1\},\qquad
  \{0_0,0_1,1_0,1_1,2_0,2_1,3_0\},
\]
writing $i_\delta$ for $(i,\delta)$. With $a=0_0$ and
$b=3_0$ removed we exchange $3_1$ for $0_1$.
Thus in general the two rectangles differ by a single
third difference. A common permutation of the labels gives any
third difference, so by adding one we obtain $2\Delta_{U_1}$.
Relabel again to obtain any doubled rectangle. Either sign
therefore costs at most $13$ units for $\Gamma$ and $3+13$
for $2\Delta$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:width}]
By \eqref{eq:residual} we can cancel the residual with
$O(v^3dBL^7)=O(dBL^{10})$ units. The resulting counts are
nonnegative and balanced, so we can pair actual rows.

Dividing the total order by $2n$, the starting matrices give
$4d$, each copy of \eqref{eq:unit} adds $2b$ and each final
unit adds $4B$. Both increments are divisible by eight.
The width is therefore four times an odd integer $d'$ with
\[
          d'\ll d+dL^4b+dB^2L^{10}\ll B^2L^{14},
\]
since $d\ll L^4$. This proves the theorem.
\end{proof}

\section{Choosing a prime divisor}\label{sec:test}

Take $m$ odd in $[X,2X]$ and put $\LL=\log X$. Use the
parameters in \eqref{eq:powers}. Let $R$ run over powers of
two with
\[
               \exp(\LL^{9/10})\le R,\qquad 2R\le X^{1/10}.
\]
Write $\PP_R$ for the primes in $(R,2R]$ congruent to
$1\bmod M$. Put
\[
          N_R=X/R,\qquad Y_R=R^{1/100},\qquad
                       H_R=\lfloor Y_R/\LL^4\rfloor .
\]
When $R$ is fixed we omit the subscripts. In particular
$Y,H$ exceed every fixed power of $\LL$ uniformly in $R$.

Suppose $r\in\PP_R$ divides $m$. Set $n=m/r$, so
$N/2\le n\le2N$. Use the same interval of primes for all $n$
in a block of length $H$, putting
\[
          z=H\lfloor n/H\rfloor,\qquad I_z=[z-4H,z-3H).
\]
It suffices to find primes $p,e$ such that
\begin{equation}\label{eq:test}
       p\in I_z,\qquad Y<e\le2Y,\qquad Me\mid w=2n-1-p .
\end{equation}
Indeed, set $L=De$ and $Q=w/L$. Then $g\mid Q$ and
$u=w-n=n-1-p$ is odd with $3H\le u\le5H-2$.
Also $p=w-2u-1$ and $w\le4X$. Since $L/u\gg D\LL^4$
and $gG^2=(\log\log X)^{o(1)}$, all the size conditions of
Theorem~\ref{thm:width} hold uniformly. Its bound gives
\[
               d'\ll B^2(2DY)^{14}\le R^{1/3}
\]
for large $X$. In particular $d'B/2<r$, so the addition of
widths in Section~\ref{sec:widths} gives $H(8m)$.

\section{Removing the divisor condition}\label{sec:divisor}

Put
\[
              \PP=\bigcup_R\PP_R,\qquad
              \mu=\sum_{r\in\PP}\frac1r .
\]
We will find a divisor $r\in\PP$ for which $n=m/r$ satisfies
\eqref{eq:test}, for all but $O(X/\mu)$ odd $m$ in $[X,2X]$.
There are two averages. At a fixed $R$ we average over $n$ to
remove the condition $e\mid w$. This leaves a count of primes in
a short interval. We then average this count over the prime
divisors of $m$.

For the first average write $N=N_R$, $Y=Y_R$, $H=H_R$.
Let $\varphi$ denote Euler's totient function. Put
$\lambda(p)=\log p$ for $p$ prime and $\lambda(p)=0$ otherwise.
Let $\mathcal E$ be the primes in $(Y,2Y]$ and put
$\rho=\sum_{e\in\mathcal E}1/e\asymp1/\log Y$ by the prime
number theorem. With $z=H\lfloor n/H\rfloor$ and $w=2n-1-p$,
put
\[
\begin{aligned}
 F_R(n)&=\frac{\varphi(M)}{H\rho}
       \sum_{p\in I_z}\lambda(p)\ind_{M\mid w}
                  \sum_{e\in\mathcal E}\ind_{e\mid w},\\
 f_R(n)&=\frac{\varphi(M)}H
       \sum_{\substack{p\in I_z\\p\equiv 2n-1\bmod M}}\lambda(p).
\end{aligned}
\]
Thus $F_R(n)>0$ precisely when \eqref{eq:test} has a solution,
since the primes $e$ are odd. All estimates below are uniform
in the chosen scales.

\begin{lemma}\label{lem:remove}
For every fixed $A>0$,
\[
        \sum_{N/2\le n\le 2N}|F_R(n)-f_R(n)|^2
                           \ll_A N\LL^{-A}.
\]
\end{lemma}

\begin{proof}
Take all blocks $[z,z+H)$ meeting $[N/2,2N]$, with $z$ a
multiple of $H$. On the cyclic group of order $16H$ put
\[
 \Delta_z(j)=\ind_{M\mid z+j}
          \sum_{e\in\mathcal E}\left(\ind_{e\mid z+j}-1/e\right)
                       \qquad(2H\le j<7H)
\]
and put $\Delta_z(j)=0$ elsewhere. We use the unnormalized
Fourier transform. For each frequency $\xi$ we claim that
\begin{equation}\label{eq:fourth}
       \mathbb E_z|\widehat\Delta_z(\xi)|^4\ll Y^2 ,
\end{equation}
where we average over the blocks.

Fix $z/H$ modulo $M$. For each $j$ the first indicator is now
constant. As the blocks in this class run in order, the
contribution of $e$ to $\widehat\Delta_z(\xi)$ has period $e$
and mean zero over a period, since $(HM,e)=1$. Its absolute value
is at most two, since $5H<e$. In the fourth power a term in
which some prime occurs just once has mean zero over a full
period by the Chinese remainder theorem. Only $O(Y^2)$ tuples
have no such prime. Each period is at most $(2Y)^4$ and each
class contains $\gg N/(HM)$ blocks. The total error from
incomplete periods is therefore $O(Y^8HM/N)=o(1)$, since
$Y\le X^{1/1000}$ and $N\ge X^{9/10}$. This proves
\eqref{eq:fourth}. Summing over frequencies gives
\[
    \mathbb E_z\max_\xi|\widehat\Delta_z(\xi)|^2
      \le\left(\sum_\xi\mathbb E_z|\widehat\Delta_z(\xi)|^4\right)^{1/2}
      \ll Y\sqrt H .
\]

Put $a_z(i)=\lambda(z+i)$ for $-4H\le i<-3H$ and zero elsewhere
on the same group. For $n$ in the block we have
\[
 \frac{H\rho}{\varphi(M)}(F_R(n)-f_R(n))
       =(a_z*\Delta_z)(2(n-z)-1).
\]
Indeed $w-z=2(n-z)-1-i$ lies in $[2H,7H)$ for these $i$.
The $H$ output positions are distinct modulo $16H$. By Parseval
the sum of squares of the right hand side on the block is
$\ll H\LL^2\max_\xi|\widehat\Delta_z(\xi)|^2$. Thus
\[
 \frac1N\sum_{N/2\le n\le2N}|F_R(n)-f_R(n)|^2
          \ll\frac{\varphi(M)^2\LL^2Y}{\rho^2H^{3/2}}
          \ll_A\LL^{-A},
\]
since $H\asymp Y/\LL^4$ and $Y$ exceeds every fixed power of
$\LL$.
\end{proof}

\subsection{A second moment on multiples}
Write $g_R(n)=f_R(n)-1$. In expanding the square of a sum over
divisors of $m$, we will need a bound for $g_R(m/r)$ when a
second prime divides $m/r$.

\begin{lemma}\label{lem:multiples}
Let $d$ be one or a prime at most $X^{1/10}$. If
$K\asymp X/(Rd)$, then
\[
                    \sum_{K\le k\le2K}|g_R(dk)|^2\ll K ,
\]
with the constant depending only on the comparison constants.
\end{lemma}

\begin{proof}
It suffices to bound the second moment of $f_R(dk)$. For each
$k$ enlarge the sum in its definition to all $\lambda(dk-j)$
with
\[
             3H\le j\le5H,\qquad j\equiv1-dk\bmod M .
\]
Fix a class $k=k_0+Ml$. The shifts $j$ form a progression of
$U\ll H/M$ terms. After multiplication by $(\varphi(M)/H)^2$,
the diagonal terms contribute $O(M\LL^2/H)=o(1)$ per $k$.

For distinct shifts $j,j'$ apply \cite[Lemma~5.1]{Y} to
\[
             dMl+dk_0-j,\qquad dMl+dk_0-j' .
\]
The interval for $l$ has length $T=K/M$ with $\log T\asymp\LL$,
and the values are $\asymp X/R$, hence larger than $T^{1/100}$.
The product of the leading coefficients times the determinant
is $(dM)^3(j-j')$. Since $dM$ has at most two distinct prime
factors, restoring the two logarithms gives
\[
 \sum_{\substack{K\le k\le2K\\ k\equiv k_0\bmod M}}
       \lambda(dk-j)\lambda(dk-j')
       \ll \frac K M \prod_{\substack{\ell\mid j-j'\\\ell>2}}
                          (1+4/\ell)
\]
over primes $\ell$. The odd prime divisors of $j-j'$ are
exactly those of the difference of the progression indices.
For a fixed index at most $2U/h$ other indices differ from it
by a multiple of $h$. Expanding the product over squarefree
divisors, its sum over ordered pairs of distinct indices is
therefore at most
\[
                    2U^2\prod_{\ell>2}(1+4/\ell^2)\ll U^2 .
\]
Summing over the $M$ classes and multiplying by
$(\varphi(M)/H)^2$ gives the result.
\end{proof}

\section{Divisors of different sizes}\label{sec:separate}

Suppose $r\in\PP_R$, $s\in\PP_S$ and $m=rsk$. If $S\ge R^{300}$
then $H_S\gg R^3/\LL^4$. This lets us average $g_S(rk)$ over
$r$ while keeping $s$ fixed. In particular $g_R(sk)$ is
constant in this average.

\subsection{A sum over primes}
We first record the estimate we need for the primes $r$.
We give the details to specify how large the frequency must be
for a given saving.

\begin{lemma}\label{lem:twist}
For every fixed $A>0$ and $\LL^{A+12}\le|\tau|\le X^2$,
\[
                 \sum_{r\in\PP_R}r^{i\tau}\ll_A R\LL^{-A}.
\]
\end{lemma}

\begin{proof}
Let $\chi$ be a Dirichlet character modulo $M$ and $\Lambda$
the von Mangoldt function. For $y\in\mathbb Z+1/2$, $y\asymp R$, take
$b=1+1/\log R$ and $T=\LL^{A+10}$. Truncated Perron inversion
gives
\[
 \sum_{n\le y}\Lambda(n)\chi(n)n^{i\tau}
   =\frac1{2\pi i}\int_{b-iT}^{b+iT}
       -\frac{L'}{L}(z-i\tau,\chi)\frac{y^z}{z}\,dz
       +O(y\LL^2/T).
\]
Indeed outside $[y/2,2y]$ the error is
$\ll y^b T^{-1}\sum_{n\ge1}(\log n)n^{-b}\ll y\LL^2/T$.
Inside this interval it is
$\ll\LL\sum_{y/2\le n\le2y}\min(1,y/(T|n-y|))\ll y\LL^2/T$.

Put $\eta=c\LL^{-2/3}(\log\LL)^{-1/3}$ with $c>0$ sufficiently
small. Move the segment to $\Re z=1-\eta$. The heights of
$z-i\tau$ in the rectangle have absolute value between
$|\tau|/2$ and $3X^2$. At every such height $t$ the disk of
radius $5\eta$ about $1+2\eta+it$ is free of zeros by
\cite[Theorem~1.1]{Kh}, since $M\le\LL$. It also misses the
pole for the principal character.

On these disks $|L(u,\chi)|\le X^{O(1)}$, by partial summation
from $\sum_{n\le v}\chi(n)=c_\chi v+O(M)$, where $c_\chi$ is
the mean over a period. Here one separates $c_\chi u/(u-1)$
before continuing the integral to $\Re u>0$. At the center the
Euler product gives a logarithm of absolute value at most
$\log\zeta(1+2\eta)$. By Borel--Carath\'eodory this branch of
$\log L$ is $O(\LL)$ on the disk of radius $4\eta$. Cauchy's
estimate gives $L'/L\ll\LL/\eta\ll\LL^2$ on the disk of radius
$3\eta$, covering the required strip.

The horizontal integrals are $\ll y\LL^2/T$ and the new vertical
integral is $\ll y^{1-\eta}\LL^2\log T$. Since
$\eta\log R\gg\LL^{7/30}(\log\LL)^{-1/3}$, the sum is
$\ll_A R\LL^{-A}$. Take differences at half-integers to obtain
the same bound on every initial segment of $(R,2R]$. Average
over characters, discard the proper prime powers at cost
$O(\sqrt R\LL^2)$ and apply partial summation with $1/\log n$.
\end{proof}

\subsection{Averaging over the smaller prime}
\begin{lemma}\label{lem:separate}
Suppose $S\ge R^{300}$, $s\in\PP_S$ and $K=X/(RS)$. For every
fixed $A>0$,
\[
 \sum_{K/4\le k\le2K}
    \left|\sum_{\substack{r\in\PP_R\\X\le rsk\le2X}}
                 g_S(rk)\right|^2\ll_A KR^2\LL^{-A}.
\]
\end{lemma}

\begin{proof}
Fix $k\equiv d\bmod M$. Since $r\equiv1\bmod M$, the residue
tested in $f_S(rk)$ is always $2d-1\bmod M$. For real $x>0$ put
\[
 G_d(x)=\ind_{[X/s,2X/s]}(x)
     \left(\frac{\varphi(M)}{H_S}
       \sum_{\substack{p\in[z-4H_S,z-3H_S)\\p\equiv2d-1\bmod M}}
                          \lambda(p)-1\right),
       \qquad z=H_S\lfloor x/H_S\rfloor .
\]
Thus the inner sum is $\sum_{r\in\PP_R}G_d(rk)$. We have
$\|G_d\|_\infty\ll M\LL$ and for every interval $I$ and fixed
$C>0$,
\begin{equation}\label{eq:primitive}
                   \int_I G_d(x)\,dx\ll_C N_S\LL^{-C}.
\end{equation}
Indeed on consecutive full blocks inside $I\cap[X/s,2X/s]$
the prime intervals are consecutive as well. The integral
there is $\varphi(M)$ times a single weighted prime count
minus the interval length. Use Siegel--Walfisz~\cite{SW} at
the two endpoints, both $\asymp N_S$, since $2d-1$ is odd
and $M$ is a power of two. The two partial blocks cost
$O(H_SM\LL)$.

Write
\[
                 \widehat G_d(\tau)=
                 \int_0^\infty G_d(x)x^{-i\tau}\frac{dx}{x}.
\]
On $|\tau|\le\LL^{B_0}$ this is $\ll_{B_0,C}\LL^{-C}$ for fixed
$B_0,C>0$, by partial integration in \eqref{eq:primitive} with
a larger exponent. By Plancherel its squared integral over
$\mathbb R$ is $O(M^2\LL^2)$. For $|\tau|>X^2$, integration
on the $O(N_S/H_S)$ constant pieces gives
\[
          |\widehat G_d(\tau)|\ll
                   \frac{N_SM\LL}{H_S|\tau|}.
\]
Thus the squared integral on this tail is
$\ll (N_SM\LL/(XH_S))^2\ll_C\LL^{-C}$ for every fixed $C$,
since $N_S\le X$ and $H_S$ exceeds every fixed power of $\LL$.

By Plancherel in $\log x$,
\[
 \int_0^\infty\left|\sum_{r\in\PP_R}G_d(rx)\right|^2\frac{dx}{x}
  =\frac1{2\pi}\int_{\mathbb R}|\widehat G_d(\tau)|^2
                 \left|\sum_{r\in\PP_R}r^{i\tau}\right|^2d\tau
  \ll_A R^2\LL^{-A}.
\]
For the middle range $\LL^{B_0}\le|\tau|\le X^2$ use
Lemma~\ref{lem:twist} with exponent $A+4$ and $B_0=A+16$.
On the other two ranges use the trivial bound for the prime sum.

For each $r$, the values $G_d(rk)$ and $G_d(rx)$ can differ
for $x\in[k,k+1)$ on at most $O(1+N_S/H_S)$ such unit
intervals, one for each possible boundary. By Cauchy--Schwarz
over $r$, the sum over $k$ of the integrals of the squared
difference of the sums is
\[
           \ll R^2(1+N_S/H_S)M^2\LL^2
           \ll_A KR^2\LL^{-A},
\]
since $N_S=RK$ and $H_S\gg R^3/\LL^4$. On the intervals in
question $dx\ll K\,dx/x$. We obtain the claimed bound for
one residue class. Summing over $d$ costs a factor $M$, which
we absorb by increasing $A$.
\end{proof}

\section{Counting the orders}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Siegel--Walfisz~\cite{SW} and partial summation,
\[
        \mu=\frac{\tfrac1{10}\log\log X+O(1)}{\varphi(M)}
                         =(\log\log X)^{1-o(1)} .
\]
Indeed the double logarithms of the lower and upper endpoints
of the prime range are $\tfrac9{10}\log\log X+O(1)$ and
$\log\log X+O(1)$, respectively. Among odd $m$ in $[X,2X]$
the number of prime divisors in $\PP$ has mean $\mu+o(1)$
and variance at most $\mu+o(1)$. To see this, count odd
multiples of $r$ or of two distinct primes $r,s$ with error
$O(1)$ each. There are at most $X^{1/5}$ ordered pairs.
Thus all but $O(X/\mu)$ of these $m$ have at least $\mu/2$
such divisors.

We claim that
\begin{equation}\label{eq:divisormoment}
 \sum_{\substack{X\le m\le2X\\m\text{ odd}}}
      \left|\sum_R\sum_{\substack{r\in\PP_R\\r\mid m}}g_R(m/r)
      \right|^2\ll X\mu .
\end{equation}
The diagonal terms contribute $\ll X\mu$ by
Lemma~\ref{lem:multiples} with $d=1$. Take distinct $r\in\PP_R$
and $s\in\PP_S$ with $R\le S$ and write $m=rsk$. For
$S<R^{300}$ the absolute contribution of this pair is
$\ll X/(rs)$ by Cauchy--Schwarz and Lemma~\ref{lem:multiples}
with $d=s,r$. For each $r$ the reciprocal sum over all primes
from $R$ to $2R^{300}$ is bounded by an absolute constant.
This gives another $O(X\mu)$.

For $S\ge R^{300}$ fix $s$ and sum over $r$ first, retaining
the signs. With $K=X/(RS)$ the contribution is
\[
       \sum_{\substack{K/4\le k\le2K\\k\text{ odd}}}
              g_R(sk)
            \sum_{\substack{r\in\PP_R\\X\le rsk\le2X}}g_S(rk).
\]
By Cauchy--Schwarz and Lemmas~\ref{lem:multiples}
and~\ref{lem:separate} this is $\ll KR\LL^{-4}$, using three
dyadic intervals for $k$ and exponent eight in the latter lemma.
Summing over at most $2S$ choices of $s$ and $O(\LL^2)$ pairs
of scales costs $o(X)$. This proves \eqref{eq:divisormoment}.

Finally Lemma~\ref{lem:remove} and Cauchy--Schwarz give
\[
 \sum_{\substack{X\le m\le2X\\m\text{ odd}}}
    \sum_R\sum_{\substack{r\in\PP_R\\r\mid m}}
         |F_R(m/r)-f_R(m/r)|
      \ll \LL^{-2}\sum_R|\PP_R|N_R\ll X\mu\LL^{-2}.
\]
Outside $O(X/\mu)$ exceptions, the inner sum in
\eqref{eq:divisormoment} has absolute value at most $\mu/8$,
the sum of the absolute replacement errors is at most $\mu/8$,
and the divisor count is at least $\mu/2$. For every remaining
$m$ we have
\[
              \sum_R\sum_{\substack{r\in\PP_R\\r\mid m}}
                   F_R(m/r)\ge\mu/4 .
\]
Some divisor therefore gives \eqref{eq:test}, proving $H(8m)$.

For general $m=2^a u$ with $u$ odd, $H(8u)$ implies $H(8m)$
by tensoring with a Sylvester matrix of order $2^a$. There are
$O(\sqrt X\log X)$ integers $m\le X$ with $u<\sqrt X$. For each
$a$ sum the odd estimate over dyadic intervals up to $X/2^a$
meeting $[\sqrt X,X]$. Their double logarithms are comparable
to $\log\log X$ and their lengths sum to $O(X/2^a)$. Summing
over $a$ gives at most $X(\log\log X)^{-1+o(1)}$ exceptions up
to $X$. Taking $X=x/8$ gives $D(x)\ge x/8-o(x)$.
\end{proof}

\section*{Acknowledgment of AI assistance}
OpenAI's ChatGPT and Codex were used extensively to develop the
matrix construction and counting argument, search the literature,
draft the manuscript and check the proofs. Python was used to check
finite examples of the constructions.

\end{document}